\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}

\title{A Berry--Esseen Theorem for Reduced Rubik's Cube Scrambles}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{2 January 2027}
\hypersetup{pdftitle={A Berry--Esseen Theorem for Reduced Rubik's Cube Scrambles},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
In a face scramble with no immediate repeats, reduction on each axis preserves the endpoint but loses information about the history. We prove a bivariate local limit theorem for the reduced length and the number of double blocks. For the negative logarithm of the probability of the reduced word, the correct centering to within bounded error is $nh+\frac12\log n$. We obtain a Berry--Esseen bound of order $n^{-1/2}$ and determine the best possible total variation distance if the reduced words may be assigned freely to a prescribed number of outcomes in the central window. Exact finite calculations show why the limit alone cannot decide mixing at twenty moves.
\end{abstract}

\section{A walk with face memory}
How much information about a scramble survives the elementary cancellations of successive turns? This question can be studied before imposing the remaining relations of the physical cube. It leads to a local limit problem with two coordinates, and to a constraint on how closely any map of the reduced words can approximate a uniform distribution.
Choose the first face uniformly on a fixed $3\times3\times3$ cube. At each subsequent step choose the opposite of the preceding face with probability $r$ and each adjacent face with probability $(1-r)/4$. Throughout, $0<r<1$ is fixed. Choose each angle independently and uniformly among the three nonidentity powers. As in Qu \cite{qu}, combine powers on opposite faces modulo four, erase identities and continue until the axes of consecutive blocks differ. In the free product $(C_4\times C_4)^{*3}$ this gives the element $W_n$ after $n$ turns, written in normal form.

Let $Y_n=(L_n,B_n)$ count the remaining letters and the blocks of size two. The remaining number of single blocks is $L_n-2B_n$. Put $w_n(w)=\PP(W_n=w)$ and $I_n=-\log w_n(W_n)$, with natural logarithms. Write $\Phi$ for the standard normal distribution function and $[\,\cdot\,]$ for coordinatewise nearest integer.

\begin{theorem}\label{main}
There are a vector $\mu$, a positive definite matrix $\Sigma$ and positive constants $h,\sigma$ given below such that for $Z\sim N(0,\Sigma)$,
\begin{align}
 \|\mathcal L(Y_n)-\mathcal L([n\mu+\sqrt n Z])\|_{\TV}
     &=O_r(n^{-1/2}),\label{lattice}\\
 \sup_u\left|\PP\left\{\frac{I_n-nh-\tfrac12\log n}{\sigma\sqrt n}
                \le u\right\}-\Phi(u)\right|&=O_r(n^{-1/2}).\label{info}
\end{align}
In particular every nonzero linear combination of the coordinates of $Y_n$, centered at the corresponding projection of $n\mu$ and scaled by the corresponding Gaussian standard deviation, has a standard normal approximation with Kolmogorov error $O_r(n^{-1/2})$, uniformly in the direction.
\end{theorem}

Bordenave and Dubail \cite{bd} study walks on groups with an auxiliary color, including walks on free products. The preceding face serves as the color here. Gilch \cite{gilch} treats drift and entropy for mixtures of walks on factors. Here the input letters have memory and the information is for a specified time. Our generating function has the quasi-power form studied by Heuberger and Kropf \cite{hk}. We give the Fourier argument since the proof for $I_n$ uses relative errors of individual lattice probabilities. The free product distinguishes words which agree on the physical cube. We keep this distinction throughout.

\section{The generating function}
For $w$ in the free product set
\[
 c=\tfrac32(1-r),\qquad
 G_w(z)=\one_{\{w=e\}}+c\sum_{n\ge1} w_n(w)z^n,\qquad H=G_e.
\]
Let $f_s=G_s/H$ and $f_d=G_d/H$ for a specified single and double. With $a_s=(1,0)^t$, $a_d=(2,1)^t$, $c_s=12$, $c_d=18$, put
\[
 U(z,t)=\sum_{i=s,d} c_i f_i(z)\exp(t\cdot a_i).
\]
\begin{lemma}\label{factor}
A word of length $l$ with $b$ doubles has $G_w=H f_s^{l-2b} f_d^b$. In particular
\begin{equation}\label{mgf}
 1+c\sum_{n\ge1}\E\exp(t\cdot Y_n)z^n
      =H(z)\frac{1+U(z,t)/2}{1-U(z,t)}.
\end{equation}
\end{lemma}
\begin{proof}
We recall the run calculation in \cite[Section 4]{memory}. In one factor write $S,T$ for the sums of the six singles and nine doubles. Give the first letter of a run weight $(1-r)z/12$ and each later letter $rz/3$. This accounts for the factor $c$ at the start. More explicitly, write $x_k=(3^k+3(-1)^k)/4$ and $y_k=(3^k-(-1)^k)/4$ for the counts at zero and at each specified nonzero residue after $k$ powers. These follow by the recursion $x_{k+1}=3y_k$, $y_{k+1}=x_k+2y_k$ from $(1,0)$. With $i=\lceil k/2\rceil,j=\lfloor k/2\rfloor$ and $k\ge1$, the run coefficient is
\[
 [z^k]L=\frac{1-r}{12}(r/3)^{k-1}
 \big(2x_i x_j e+(y_i x_j+x_i y_j)S+2y_i y_j T\big).
\]
Thus the series $L$ lies in the span of $e,S,T$. This span is closed by counting pairs of residues. For $A=L/(1+L)$ the full series $G$ satisfies $G=1+\sum_j A_jG$, since its part $G_j$ starting on axis $j$ equals $L_j(G-G_j)$.

Solve recursively in positive degrees for $f=e+f_s S+f_d T$ and $u=[e](Af)$ using
\[
 (1-2u)(f-e)=Af-ue .
\]
Substituting the proposed product with $H=(1-3u)^{-1}$ into the equation for $G$, each axis different from the first contributes $u$ times the product. The first axis contributes the corresponding coefficient of $Af$ times the tail product including $H$. At the identity there are three contributions $uH$. This proves the formula by uniqueness and identifies the two ratios. For $l>0$ the number of words is
\begin{equation}\label{count}
 M_{lb}=\tfrac32\,12^{l-2b}18^b\binom{l-b}{b}.
\end{equation}
There are three first axes and two choices thereafter. Summing over blocks gives \eqref{mgf}.
\end{proof}

\begin{lemma}\label{phase}
The functions $H,f_s,f_d$ are analytic in a neighborhood of the closed unit disk. For $i=s,d$,
\[
 |f_i(z)|\le f_i(|z|)\quad (|z|\le1),\qquad
 |f_i(e^{iu})|< f_i(1)\quad (0<|u|\le\pi).
\]
Moreover $v_i=(z\partial_z)^2\log f_i(1)>0$, where the derivative is taken before evaluation.
\end{lemma}
\begin{proof}
Condition on the lengths of the successive axis runs in $n$ steps. At each run the axis differs from the preceding raw axis and is otherwise uniform. The probability of matching the current top axis is at most $1/2$. For any fixed length the run product has each atom at most $1/3$, by exposing one power last. Hence the block height increases with probability at least $1/3$ and decreases with probability at most $1/6$. For $\rho>1$ sufficiently close to one, the conditional mean of $\rho^{-\Delta\mathrm{height}}$ is bounded by a constant $q<1$. The run count has law $1+\mathrm{Bin}(n-1,1-r)$. It follows that the probability of any bounded height decays exponentially.

At the first positive return to $e$, conditional on its time the preceding face is uniform by symmetry. The probability of another return at any specified lag is therefore the return probability of the original walk. With $R$ the generating function of that return, renewal gives $H=(1+(c-1)R)/(1-R)$. Finiteness of expected visits gives $R(1)<1$. Since $|c-1|<1$ and $|R(z)|\le R(1)$ on the closed disk, $H$ is zero-free there. The bounded-height estimate makes all three numerator series analytic on a larger disk. Compactness therefore gives the required neighborhood for the ratios too. Apply the triangle inequality to a word of $k$ blocks all of type $i$ on alternating axes, and take $k$th roots followed by $k\to\infty$. This gives the first inequality and, by the maximum modulus principle, radial monotonicity on the positive radius.

For the strict inequality let $P$ act on words with the preceding face recorded, using a fictitious uniform face initially. Both $P^4$ and $P^9$ dominate positive multiples of the identity. For preceding face $A$ and opposite $B$, use $B A B^{-1} A^{-1}$. For length nine insert between the first two turns the string $C D C^2 D^{-1} C$ on another opposite pair. Both strings preserve the word and end on $A$.

For $j=4,9$ write $P^j=\alpha I+(1-\alpha)R_j$ with $0<\alpha<1$ and $R_j$ stochastic. Expand the resolvent as
\[
 \frac{\sum_{a<j,\ a\ge0}z^aP^a}{1-\alpha z^j}
 \sum_{m\ge0}\left(\frac{(1-\alpha)z^j}{1-\alpha z^j}\right)^m R_j^m .
\]
For an endpoint of height $k$ only $m\ge\lfloor k/j\rfloor$ contribute. The endpoint series at one converges, justifying comparison there by nonnegativity and radial limits. Comparing at $z=e^{iu}$ with one and again taking $k$th roots gives
\[
 |f_i(e^{iu})|/f_i(1)\le
 \left((1-\alpha)/|1-\alpha e^{iju}|\right)^{1/j}.
\]
The lengths are coprime. Near zero the logarithm on the right has a strictly negative quadratic coefficient, proving the last assertion.
\end{proof}

\section{The pole and the local estimate}
At $t=0$ the left side of \eqref{mgf} is $1+cz/(1-z)$. Thus $U(1,0)=1$, $U_z(1,0)=3H(1)/(2c)>0$, and $U(x,0)<1$ for $0\le x<1$. By Lemma~\ref{phase}, $1-U(z,i\theta)$ has no zero for $|z|\le1$ except at $z=1$, $\theta=0$ modulo $2\pi$. For $|z|<1$ use $|U(z,i\theta)|\le U(|z|,0)$. On the unit circle away from one the strict inequalities apply to both terms. At one equality to one requires both phases to be trivial, since the two vectors $a_i$ form a unimodular basis.

Near zero define the analytic $K$ by $K(0)=0$ and $U(e^{-K(t)},t)=1$. Isolating the simple pole in a slightly larger disk yields, for complex $t$ sufficiently small,
\begin{equation}\label{qp}
 \E e^{t\cdot Y_n}=A(t)e^{nK(t)}+O(e^{-\epsilon n}),\qquad
 A(t)=\frac{3H(z)}{2czU_z(z,t)}\bigg|_{z=e^{-K(t)}}.
\end{equation}
Here $A(0)=1$. The remainder follows by integrating on the outer circle. Off any fixed neighborhood of zero on the Fourier torus the same exponential bound holds for the whole coefficient, also for sufficiently small real tilts, by compactness and the zero exclusion.

Put $p_i=c_i f_i(1)$, $m_i=(z\partial_z)\log f_i(1)$ and $m=\sum p_i m_i=U_z(1,0)$. Implicit differentiation gives
\begin{align}
 \mu&=\nabla K(0)=m^{-1}\sum_i p_i a_i,\notag\\
 \Sigma&=K''(0)=m^{-1}\sum_i p_i
 \left\{(a_i-m_i\mu)(a_i-m_i\mu)^t+v_i\mu\mu^t\right\}.\label{cov}
\end{align}
Here the notation $v_i$ means $((z\partial_z)^2\log f_i)(1)$. In differentiating, the first logarithmic derivative of summand $i$ in a direction $d$ is $d\cdot(a_i-m_i\mu)$ and its second is $v_i(d\cdot\mu)^2-m_i d^t\Sigma d$. Summing second derivatives gives \eqref{cov}. A null vector would be orthogonal first to $\mu$, then to both $a_i$. Thus the Hessian is positive definite.

Write $\varphi_\Sigma$ for the normal density and $x=(y-n\mu)/\sqrt n$. Uniformly for $|x|\le n^{1/12}$ we claim
\begin{equation}\label{local}
 \PP(Y_n=y)=n^{-1}\varphi_\Sigma(x)
          \left(1+O((1+|x|^3)/\sqrt n)\right).
\end{equation}
For $y/n$ near $\mu$ choose the small real $t$ with $\nabla K(t)=y/n$. Fourier inversion of the tilted coefficients gives
\[
 \PP(Y_n=y)=\frac{A(t)\exp(nK(t)-t\cdot y)}
 {2\pi n\sqrt{\det K''(t)}}(1+O(n^{-1/2})).
\]
Indeed in a fixed small ball the centered exponent divided by $n$ is
$-\theta^t K''(t)\theta/2+O(|\theta|^3)$ with real part at most $-c_0|\theta|^2$ for $c_0>0$. On scaling $\theta=u/\sqrt n$, the error in the integrand after removing the real exponential is bounded by $C(|u|+|u|^3)e^{-c_1|u|^2}/\sqrt n$ by interpolation of the exponents. The complement contributes exponentially little by \eqref{qp} and the torus bound, shrinking the tilts if needed. Taylor expansion at $t=0$ gives \eqref{local} since the exponent becomes $-x^t\Sigma^{-1}x/2+O(|x|^3/\sqrt n)$.

Outside this range both tails are $O(\exp(-c_2 n^{1/6}))$ by exponential Markov bounds applied to signed coordinates in \eqref{qp} with tilts of order $n^{-5/12}$. Summing \eqref{local} costs $O(n^{-1/2})$ in absolute error. Replacing the Gaussian values by their cell integrals costs the same, since the gradient on each cell is bounded by $C(1+|x|)e^{-c_3|x|^2}$. This proves \eqref{lattice}. Rounding moves any unit projection by at most one, giving the projection assertion by the bounded densities after scaling.

\section{Information and rounding}
Define $g$ by $g\cdot a_i=\log(c_i/p_i)$ for $i=s,d$ and set
\[
 h=g\cdot\mu,\qquad \sigma^2=g^t\Sigma g.
\]
Both are positive. In the range of \eqref{local} the block counts are in the interior, with proportions $p_i+O(|x|/\sqrt n)$. Stirling's formula in \eqref{count} gives
\[
 \log M_{lb}=nh+\sqrt n\,g\cdot x-\tfrac12\log n+O(1+|x|^2).
\]
Indeed the degree-one part as a function of the two block counts $k_i$ is $\sum k_i\log(c_i\sum_j k_j/k_i)$. Its derivatives at $k_i=np_i/m$ are $g\cdot a_i$ and its second derivatives locally are $O(1/n)$. By Lemma~\ref{factor}, on $Y_n=y$,
\begin{equation}\label{self}
 I_n=\log M_{lb}-\log\PP(Y_n=y)
      =nh+\tfrac12\log n+\sqrt n\,g\cdot x+O(1+|x|^2).
\end{equation}
In particular the logarithmic term has positive sign. Also $\E I_n=nh+\frac12\log n+O(1)$ by differentiating \eqref{qp} and using $I_n=O_r(n)$ on the support, since each admissible raw history has probability at least exponential in $-n$.

Couple $Y_n$ with the rounded Gaussian in \eqref{lattice}, allowing disagreement with probability $O(n^{-1/2})$. In \eqref{self} rounding contributes only bounded additional error. Uniformly in $u$, the event
\[
 |g\cdot Z-u|\le C(1+|Z|^2)/\sqrt n
\]
has probability $O(n^{-1/2})$. On the annulus $j\le |Z|<j+1$ the strip has area at most $C'(j+1)^3/\sqrt n$ and the density is bounded by $C''e^{-c_4 j^2}$. Summation proves \eqref{info} and completes Theorem~\ref{main}.

\section{What word weights alone can prove}
The unrestricted assignment problem is the intrinsic randomness problem of information theory. Hayashi \cite{hayashi} gives second-order asymptotics for general sources. Here local control of the word probabilities also gives exact attainment of an excess-mass bound in the central window.
Let $M\ge1$ be an integer, $U_M$ uniform on $M$ points and $d_n^*(M)$ the minimum of $\|\mathcal L(F(W_n))-U_M\|_{\TV}$ over all deterministic maps $F$ to those points. Define
\[
 B_n(M)=\E(1-e^{I_n}/M)_+,\qquad
 u_n(M)=\frac{\log M-nh-\frac12\log n}{\sigma\sqrt n}.
\]
\begin{theorem}\label{map}
Uniformly in $M$,
\[
 B_n(M)\le d_n^*(M)\le B_n(M)+O_r(n^{-1/2}),\qquad
 B_n(M)=\Phi(u_n(M))+O_r(n^{-1/2}).
\]
For every fixed $A$ the equality $d_n^*(M)=B_n(M)$ holds for all sufficiently large $n$ whenever $u_n(M)\ge-A$.
\end{theorem}
\begin{proof}
Merging words can only increase the sum of the positive excesses above $1/M$. Their sum before merging is $B_n(M)$. By \eqref{info}, any interval of length one contains $I_n$ with probability at most $C/\sqrt n$. Partition $(-\infty,\log M]$ into unit intervals from the right. Summing their bounds with geometric weights gives $\E[e^{I_n}\one_{I_n\le\log M}]/M=O(n^{-1/2})$, proving the normal approximation. Similarly the number of words with $Mw_n(w)>t$ is at most $C'M/(t\sqrt n)$ by summing $\E e^{I_n}\one_{\{I_n<\log(M/t)\}}$.

Use loads $\min(1,Mw_n(w))$ and assign them in decreasing order to a least loaded bin. Capping preserves every final shortfall. At most $M$ loads exceed $t=C'/\sqrt n$ and these go to separate bins. The total capped load is $M(1-B_n(M))$. Every later load ends at height at most $1-B_n(M)+t$. Consequently the mean excess of the capped final loads above one is at most $t$ and vanishes if $B_n(M)\ge t$. Adding that excess to $B_n(M)$ gives exactly the mean shortfall. This proves both claims.
\end{proof}

For a quotient of order $M$ the lower bound is automatic. For example, if $n=(\log M)/h+s\sqrt{\log M}+o(\sqrt{\log M})$ with fixed $s$, the limiting lower bound is $\Phi(-s h^{3/2}/\sigma)$. Equality for unrestricted assignments does not supply an upper bound for the quotient. The quotient map must preserve every group relation.

\section{The twenty-move scale}
At the optimum of \cite{memory}, $r=(2x^2-x-1)/(4x-6)$ with $x$ the root of $44x^4-100x^3+43x^2+10x-1$ in $(0.8548,0.8549)$. We find
\begin{align*}
 \mu&\simeq(0.96910604,\,0.12205408)^t,&
 \Sigma&\simeq\begin{pmatrix}0.05559753&0.00115068\\0.00115068&0.07921780\end{pmatrix},\\
 h&\simeq2.5035936497,& \sigma&\simeq0.6333754747.
\end{align*}
For the numerical check it suffices to truncate the three $G$ series at degree 200. Indeed at a raw step the probability of an increase in block height is at least $1-\max(r,(1-r)/2)$. The probability of a decrease is at most $\max(r,(1-r)/4)/3$ since only one power can erase a single and a double cannot be erased in one turn. Thus $\E(3^{-\Delta\mathrm{height}}\mid\mathrm{past})\le0.76$, also at zero. For heights zero and one the coefficient bound $5(0.76)^k$ follows. For derivatives through order two in $\log z$ use the tail of $\sum_{k>200}5k^2(0.76)^k$. The accompanying ball arithmetic calculation encloses the displayed parameters before rounding. An independent numerical check uses the three Fourier classes of the axis group. With $a,b$ each $3$ or $-1$ and $q=rz/3$, the run transform is
\[
 \widehat L=\frac{(1-r)z}{12}\frac{a+b+2qab}{1-q^2ab}.
\]
Indeed the even and odd alternating lengths each give a geometric sum. The factor equation gives $\widehat f=(1-3u)/(1-2u-\widehat L/(1+\widehat L))$. The three values at $(3,3),(3,-1),(-1,-1)$ have multiplicities $1,6,9$ and weighted mean one. Solving that scalar equation together with the pole equation reproduces the displayed derivatives.

For $M=8!12!3^7 2^{10}$ the following table compares limits with direct coefficient extraction. The finite probabilities use $r_0=15244422559009/10^{14}$, keeping the algebraic centering and scaling. The last two columns give Kolmogorov distances to the corresponding normal approximations.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$&$\PP(L_n=n)$&$B_n(M)$&$\Phi(u_n(M))$&length&information\\
\midrule
18&.715800&.118690&.314761&.426654&.296576\\
19&.701104&.023755&.082850&.417143&.286591\\
20&.686710&.004592&.012417&.407756&.278374\\
\bottomrule
\end{tabular}
\end{center}
In particular at 19 every continuous distribution function has length error at least $.35055$, by considering the two sides of the largest possible length. This also holds for the algebraic rule since coupling changes event probabilities by at most $(n-1)|r-r_0|<10^{-12}$ here.

At each of $n=17,18,19,20$ the equality $d_n^*(M)=B_n(M)$ holds for the algebraic optimum itself. Indeed each positive history probability is at most $(1+2\cdot10^{-14})^{19}<1+10^{-12}$ times its value at $r_0$, by the two transition ratios. The support is unchanged. Use the majorant loads
\[
 t_w=\min\{1,(1+10^{-12})M w_n^{(0)}(w)\}
\]
with $w_n^{(0)}$ evaluated at $r_0$. Grouping by $(l,b)$, the integer check in \texttt{robust.py} verifies for every positive majorant load $t$ that
\[
 \#\{w:t_w\ge t\}\le M\quad\text{or}\quad
 \sum_{t_w\ge t} t_w\le M(1-t).
\]
In the first case the entire group fits in empty bins in decreasing order. In the second case even the final item of that size sees a bin of load at most $1-t$. Thus the majorants fit, and so do the true capped loads in the same assignment. This proves the equality without a continuity loss.

On the fixed physical cube the endpoint information is a different variable. Its probabilities converge uniformly to $1/M$, so this information tends uniformly to $\log M$. Even after deterministic rescaling a sequence of laws supported on at most $M$ points cannot converge weakly to a nondegenerate Gaussian, by testing $M+1$ disjoint open intervals. Convergence follows directly for every $0<r<1$. On the cube with previous face, any desired turn can be preceded by a four-turn identity on another pair of opposite faces avoiding the previous and desired faces. Such a pair exists since there are three axes. Identity loops on any chosen opposite pair can end on either face, and one may use an intermediate pair to avoid a repeated face. This gives irreducibility. The loops of lengths four and nine above give aperiodicity and the uniform product law is invariant. The normal fluctuation in Theorem~\ref{main} concerns the information before evaluation on the cube.

\noindent The \href{https://github.com/long-mathematics/rubiks-cube-analysis/tree/bac637534cd976be137ee0a16e45a917c99992ff/checks/normal}{verification files} are archived with the paper.

\paragraph{Acknowledgment of AI assistance.}
OpenAI Codex developed the arguments, performed the calculations and drafted the manuscript.
A second pass with Codex checked the arguments and computations and revised the text.
\begingroup\small\raggedright

\endgroup
\end{document}